\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Monotone upper DNF compression: a counterexample and sharp bounds},pdfauthor={Obinna Okechukwu},pdfsubject={One-sided Boolean approximation},pdfkeywords={DNF compression, monotone Boolean functions, spread, dual tribes, stability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\title{Monotone upper DNF compression: a counterexample and sharp bounds}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Monotone upper DNF compression asks whether a monotone disjunctive normal form of width $w$ can be replaced by a small monotone DNF that accepts every positive input and makes few additional errors under the uniform measure. Lovett, Solomon and Zhang (2019) conjectured that size exponential in $w$ suffices at fixed error, even with the width of the upper formula restricted to $w$. We disprove this conjecture: for a conjunction of $w=2^r$ nonempty blocks of $r$ bits, the optimal size is $r^{(-\log(e^{-1}+\varepsilon)+o(1))w}$ at fixed error $0<\varepsilon<1-e^{-1}$. We extend the selection and survival argument to independent symmetric families of minimal positive inputs, obtaining sharp bounds in terms of the probability of local failure, the spread of the minimal inputs and the expected number of bits missing from a nearest minimal positive input on a uniform input. This gives sharp asymptotic rates for threshold and perfect-matching blocks including regimes in which exponential-in-width size is possible and others in which it is not. For an arbitrary monotone Boolean function, replacing each variable by an OR of $r$ bits relates the minimum upper DNF size to the minimum upper approximation width on the original variables under bias $1-2^{-r}$. We compute the resulting sharp fixed-error exponent when all but one of the blocks must be nonempty. For the original conjunction we prove stability near the sharp monotone bound and determine the logarithm of the minimum size with at most $b$ negative literals per term and target measure $e^{-\tau}$, $0<\tau<1$: it is $(\tau+o(1))w\log(1/m_b)$, where $m_b=1/r$ if $b\le r$ and $m_b=\max\{1/r,1-2^{r/b-1}\}$ otherwise. The main results have been formalized in Lean.
\end{abstract}
\section{Introduction}
A disjunctive normal form (DNF) represents a Boolean function as an OR of terms, each of which is an AND of literals (variables or their negations). Its size is the number of terms and its width is the largest number of literals in a term. When every literal is positive, the formula is monotone: changing zeros to ones can only increase its value. We use $\mu(H)=\Prb(H=1)$ for a Boolean function $H$ under the uniform distribution on its input bits. An upper approximation $G$ of $F$ must satisfy $G(x)\ge F(x)$ for every input $x$; its error is $\mu(G)-\mu(F)$. Throughout the paper we delete inconsistent terms and repeated literals, allow the empty term, and use natural logarithms except where a base is specified.

A useful way to compress a DNF is to identify a family of terms with a common part whose remaining parts have a high probability of being satisfied by at least one term. Such families are called approximate or robust sunflowers; Rossman \cite[Section~4]{Rossman} developed them for monotone circuit lower bounds. In the DNF setting, Gopalan, Meka and Reingold \cite[Theorem~1.1]{GMR} used sunflower bounds to prove that a width-$w$ DNF can be sandwiched between width-$w$ lower and upper DNFs of size $(w\log(1/\varepsilon))^{O(w)}$, with small uniform error. Lovett, Solomon and Zhang \cite[Conjecture~1.5]{LSZ} conjectured that a monotone width-$w$ DNF admits a monotone upper approximation of width $w$ and size $(1/\varepsilon)^{O(w)}$. In particular, at error $1/10$ the conjecture predicts size $C^w$ for an absolute constant $C$. The direction of the pointwise inequality matters. Lovett and Zhang \cite{LZ} obtained size $(1/\varepsilon)^{O(w)}$ for ordinary approximation using the index of the first satisfied term. The subsequent decision-list compression theorem of Lovett, Wu and Zhang \cite[Theorem~1.1 and Corollary~1.5]{LWZ} yields small approximations by keeping a sublist of DNF terms, and thus gives lower approximations.

We study the conjunction of the nonemptiness indicators of $w$ disjoint blocks, each containing $r$ bits:
\begin{equation}\label{eq:F}
 F=\bigwedge_{i=1}^w\bigvee_{j=1}^r x_{ij},
 \qquad a=1-2^{-r}.
\end{equation}
Distributing the conjunction over the disjunctions gives a monotone width-$w$ DNF of size $r^w$. Each term chooses one position in every block; such a choice is called a transversal. This family has a long history in the sunflower problem, going back to the lower-bound construction of Erd\H{o}s and Rado \cite[Theorem~II]{ER}; it appears in exactly this form in Lovett, Solomon and Zhang \cite[Claim~5.1]{LSZ}, in an example concerning regularity, and in the robust-sunflower obstruction of Alweiss, Lovett, Wu and Zhang \cite[Lemma~3.1 and Claim~3.2]{ALWZ}. As a Boolean function it is a dual-tribes function; compare the tribes construction of Ben-Or and Linial \cite{BL}. We show that this very family contradicts the monotone upper conjecture. The obstruction holds without any restriction on the width of the approximating formula.

\begin{theorem}\label{thm:main}
For $r\ge2$, $w\ge1$, and every monotone DNF $G\ge F$ of size $s$,
\[
 \mu(G)\ge a^{\log_r s}.
\]
The bound is attained for $s=r^j$ with integer $0\le j\le w$. If $w=2^r\to\infty$ and $0<\varepsilon<1-e^{-1}$ is fixed, the logarithm of the minimum size of a monotone upper approximation of error at most $\varepsilon$ is
\[
 \big(-\log(e^{-1}+\varepsilon)+o(1)\big)w\log r,
\]
both with and without a width-$w$ restriction.
\end{theorem}

When $w=2^r\to\infty$, the original function has measure $\mu(F)=a^w\to e^{-1}$, so the fixed-error requirement gives an upper target of $a^w+\varepsilon$. To see the mechanism, choose a positive input with exactly one marked one in each block. Every upper approximation must accept it. Choose the first accepting term in a fixed ordering of the terms. This monotone term can name at most one position in each block. If it names $k$ blocks, it accepts a fraction $r^{-k}$ of the uniformly chosen marked inputs. If term $j$ is selected with probability $p_j>0$ and names $k_j$ blocks, then $p_j\le r^{-k_j}$. Averaging $k_j\le\log_r(1/p_j)$ over the selection gives $\E k\le\log_r s$: the concavity of the logarithm bounds the mean of $\log_r(1/p_j)$ by the logarithm of the number of selectable terms.

We connect this covering requirement to the uniform error by beginning instead with independent blocks sampled uniformly conditional on being nonempty and marking a uniformly chosen one in each. The marks have precisely the distribution just described. Independently erasing each entire block (setting all its bits to zero) with probability $2^{-r}$ produces an exactly uniform input. The selected term remains true if its named blocks have not been erased, an event of probability $a^k$. For example, with two blocks of two bits each there are four possible marked inputs. Two terms can cover them by testing the two individual positions of one block, obtaining measure $3/4$; four terms test the nonemptiness of both blocks, obtaining measure $9/16$. In general, convexity gives $\mu(G)\ge \E a^k\ge a^{\E k}\ge a^{\log_r s}$; the last inequality uses $a<1$ and the bound on the mean number of named blocks.

The same reasoning gives a selection-and-survival inequality for independent blocks with different sizes and distributions. Near equality forces the selected block set to be almost fixed, so the best approximating functions are essentially conjunctions of a fixed subset of the nonemptiness indicators. This stability conclusion follows by choosing two sets of marks on one common input and comparing their survival probabilities.

The exact bound also suggests a way to study other families. A minimal positive input is a set of ones that satisfies the function and ceases to do so if any of those ones is removed. Having selected a term on such an input, we want to understand which of its variables are lost when we return to a uniformly random input. The resulting estimates depend on the distribution of minimal positive inputs, and on how close a random input is to containing one. In Section~\ref{sec:symmetry} we sample the uniform input first and then choose a nearest minimal positive set. Suppose the minimal positive sets all have size $k$, form a family $\mathcal T$, and a group of permutations preserving $\mathcal T$ acts transitively on pairs $(T,x)$ with $T\in\mathcal T$ and $x\in T$. Then, conditional on the chosen set, each element has the same probability of being missing. If $d$ is the expected number of missing bits over all uniform inputs, this conditional probability is $d/k$. The selection cost $\gamma$ is the minimum negative logarithm of the probability that a uniform member of $\mathcal T$ contains a given nonempty subset, divided by the size of that subset (considering positive containment probabilities). The bound is asymptotically sharp in the rare-failure regime when $\gamma$ is close to $\log|\mathcal T|/k$ and the conditional mean number $d/q$ of missing bits on failure tends to one, where $q$ is the failure probability. Examples include threshold functions and the existence of a perfect matching in a bipartite graph. The result also identifies how many independent copies of a block are needed before exponential-in-width upper compression becomes possible.

There is a second way to use the marked positions. Let $f$ be any monotone Boolean function on $N$ variables. Replace each variable of $f$ by the disjunction of $r$ new bits in its own block. A monotone upper DNF for the resulting function must still be upper for $f$ when all positions other than a single marked position in each block are set to zero. The same erasure argument bounds its average error under the distribution in which each original variable is one with probability $1-2^{-r}$. With high probability no long term survives the restriction to marks. This gives a quantitative relation between the size of the upper DNF on the new variables and the minimum width of an upper DNF for $f$ under the biased measure (Section~\ref{sec:parallel}). Section~\ref{sec:widthprofile} computes the latter minimum when $f$ requires all but one variable to be one. The sharp exponent has a different form from the independent-block bound, because the approximating formula may decide globally where a failure is allowed. In deletion coordinates this becomes a covering problem; we use the clique-cover argument of Chakraborti and Loh \cite{CL} to solve it at every width.

The monotonicity requirement is essential. In a signed DNF, a term may accept a marked input but cease to accept when other ones are revealed. When $w=2^r\to\infty$, a bound of order $r=\log_2 w$ on the number of negative literals per term marks a transition. We determine the size throughout this transition: with at most $r$ negative literals per term the leading logarithmic size has order $w\log r$, whereas for budgets $b$ with $b/r\to B>1$ finite it has order $w$ at the same fixed error. The lower bound tests negative literals of a selected term until it either finds a new one or verifies the term; the upper bound uses terms that test for zeros to cover inputs with unusually many sparse blocks. For unrestricted signed DNFs, O'Donnell and Wimmer \cite[Theorem~4.2 and Corollary~4.3]{OW} already established exponential-size lower bounds for approximation of dual tribes in their two-sided setting. Our result determines the sharp leading logarithm for pointwise upper approximation on \eqref{eq:F}, with a prescribed per-term negation budget. Earlier separations between monotone and nonmonotone DNF approximators also include Blais, H{\aa}stad, Servedio and Tan \cite{BHST}; their approximation requirement does not impose this pointwise domination constraint. A related syntactic parameter is the negation width of DeMorgan circuits, introduced by Jukna and Lingas \cite{JL19} and refined in \cite{JL22}. Those results concern exact computation of monotone functions; here the number of negative literals is bounded in every term of an upper approximation, and the approximating function need not itself be monotone.

Theorem~\ref{thm:main} disproves the monotone upper conjecture (Conjecture~5 in the conference version of \cite{LSZ}). It does not disprove the unrestricted upper conjecture, Conjecture~1.4 of the arXiv version, or the weaker monotone upper bound $((\log w)/\varepsilon)^{O(w)}$ in Conjecture~5.2. The connection with the sunflower problem motivating these conjectures has led to considerably better robust sunflower bounds \cite{ALWZ,RaoCoding}; for the reverse connection through DNF compression see Li, Lovett and Zhang \cite[Section~1.4]{LLZ}, and for a recent survey see Rao \cite{RaoStory}. Related work on monotone circuit lower bounds uses those bounds to control errors when replacing families of DNF terms by their common cores \cite[Section~2]{CKR}. More recently, Cavalar et al.\ \cite[Theorem~1.1]{CFMSY} and Sheshadri \cite[Theorems~1 and~2]{Sheshadri} obtained robust sunflower and hitting bounds for distributions with limited independence. These developments concern the existence of sunflowers or the error incurred in circuit approximations, rather than the optimal size of a pointwise upper DNF for \eqref{eq:F}.

The applications to symmetric set families connect the compression problem with work on spread distributions and expectation thresholds. The expected maximal intersection between a random set and a member of a spread family appears in Talagrand \cite[Conjecture~8.4]{Talagrand}; the sharp selector result of Pham \cite[Theorem~1.4]{Pham} gives bounds on the fraction of a witness contained in a random set. Frankston et al.\ \cite{FKNP} and Park and Pham \cite{ParkPham} compare thresholds to fractional or weighted containment covers, whose cost differs from the actual measure of an upper formula considered here. Section~\ref{sec:symmetry} gives the precise comparison with a generic thinning bound of Fang and Wang \cite{FangWang}. The biased-width question is also related to ordinary narrow-DNF approximation under biased measures, as in the work of Liu and Meng \cite{LiuMeng}, but the pointwise upper condition is preserved in our restriction to marks.

Section~\ref{sec:exact} proves the exact bound; Section~\ref{sec:product} records the selection-and-survival inequality and Section~\ref{sec:stability} proves stability. Sections~\ref{sec:symmetry}--\ref{sec:widthprofile} establish the symmetric-family bounds, the relation between width and size, and the exact rate for the function that tolerates one missing block. Section~\ref{sec:signed} returns to the original block conjunction and treats all negative-literal budget regimes; Section~\ref{sec:fourier} compares pointwise compression with mean-square Fourier approximation.

\section{The exact monotone bound}\label{sec:exact}
Let $X$ consist of independent uniform nonempty blocks. In each block choose a uniformly random occupied position, independently given $X$. Write $T$ for the set of these marks, identified with the input having ones just at those positions. By permutation symmetry within a block, each mark is uniform over its $r$ positions; the marks are independent. As $F(T)=1$, choose the first satisfied term of $G$, according to a fixed ordering of its terms. Denote the selected index by $J$ and its length by $K$. Every selected term uses $K$ distinct blocks. A particular term of length $k$ has probability at most $r^{-k}$ of being selected: if it has two literals in a block the probability is zero, and otherwise all its positions must be marked. Therefore
\begin{equation}\label{eq:budget}
 \E r^K\le s,\qquad \E K\le\log_r s.
\end{equation}
The second inequality follows from Jensen's inequality.

Independently for each block, replace $X$ by the zero block with probability $1-a$ there, leaving the other blocks intact. Denote the resulting input by $Y$. Each block is uniform (a particular nonzero block has probability $a/(2^r-1)=2^{-r}$), and the blocks remain independent. Every literal of the selected term holds on $X$, and all of them hold on $Y$ if its $K$ blocks survive. Thus
\begin{equation}\label{eq:survive}
 \mu(G)\ge \E a^K\ge a^{\E K}\ge a^{\log_r s}.
\end{equation}
Here both the convexity and the decreasing nature of $a^t$ are used. Requiring nonemptiness of any fixed $j$ blocks gives measure $a^j$ with $r^j$ terms of width $j$, including the constant true formula for $j=0$.

There is a slightly stronger finite bound. Let $L$ be the piecewise linear function joining consecutive points $(r^j,a^j)$ for $j=0,\ldots,w$, extended by the constant $a^w$ on $[r^w,\infty)$. On the nonconstant portion, the slopes are negative, each successive slope equal to the preceding slope times $a/r$. The horizontal extension preserves convexity and monotonicity. Since $K\le w$, \eqref{eq:budget} gives
\[
 \mu(G)\ge \E L(r^K)\ge L(\E r^K)\ge L(s).
\]
No assertion of equality for intermediate sizes is needed.

To prove the asymptotic part of Theorem~\ref{thm:main}, set $w=2^r$ so that $a=1-1/w$ and $a^w\to e^{-1}$. If $s\le C^w$ for fixed $C\ge1$, then $\log_r s=o(w)$ and \eqref{eq:survive} implies $\mu(G)\to1$. The error tends to $1-e^{-1}$. More precisely, for a given fixed error $\varepsilon$ in the stated range, \eqref{eq:survive} implies
\[
 \log s\ge \frac{\log(a^w+\varepsilon)}{\log a}\log r
 =\big(-\log(e^{-1}+\varepsilon)+o(1)\big)w\log r.
\]
Choosing the least $j$ with $a^j\le a^w+\varepsilon$ gives the matching upper bound; rounding increases the logarithm by at most $\log r$, and $j\le w$. This completes the proof.

The lower bound applies even to signed formulas that compute monotone functions. In fact, by a standard observation of Quine (see \cite[Section~1.1]{BHST}), from a signed DNF for a monotone function one can drop every negative literal without changing the function. An input meeting the remaining positive literals of a consistent term can be decreased by setting that term's negated positions to zero. The resulting input satisfies the original term, and monotonicity implies acceptance of the initial input. Thus allowing negative literals syntactically does not help if the approximating function must be monotone.

\section{A selection-and-survival inequality}\label{sec:product}
The proof separates two quantities: the cost in probability of selecting a term and the cost in probability of keeping it true when the input changes. A related device appears in Sheshadri \cite[Section~3.1]{Sheshadri}, who selects a satisfied term and preserves it while thinning other positions to compare two monotone DNFs under different input distributions. Here we use the selection probability to bound the number of terms needed for pointwise coverage. The following lemma expresses that separation.

\begin{lemma}\label{lem:selector}
Let $X,Y$ be coupled random points, and let $G=\bigcup_{j=1}^sG_j$ be a union of measurable sets. On an event $D$ of probability $c>0$, suppose an index $J\in\{1,\ldots,s\}$ is chosen with $X\in G_J$. Let $\mathcal H$ be a sigma-field with respect to which $D$ and this choice are measurable. Suppose for nonnegative numbers $h_j,\lambda_j$ that
\[
 \Prb(D,J=j)\le e^{-h_j},\qquad
 \Prb(Y\in G_j\mid\mathcal H)\ge e^{-\lambda_j}
 \quad\text{on }D\cap\{J=j\}.
\]
Then
\begin{equation}\label{eq:selector}
 \E[h_J\mid D]\le\log(s/c),\qquad
 \Prb(Y\in G)\ge c\exp\big(-\E[\lambda_J\mid D]\big).
\end{equation}
If $\lambda_j\le\theta h_j$ for all $j$ with $\theta\ge0$, the last bound is at least $c(c/s)^\theta$. If instead all $\lambda_j\le M$, it is at least $ce^{-M}$.
\end{lemma}
\begin{proof}
Summing the selection bounds yields $\E[e^{h_J}\mid D]\le s/c$, so convexity gives the first conclusion. For the second, use only the contributions on $D$ where the selected set contains $Y$:
\[
 \Prb(Y\in G)\ge
 \sum_j\E\!\left[\mathbf1_{D\cap\{J=j\}}
                  \Prb(Y\in G_j\mid\mathcal H)\right]
 \ge c\E[e^{-\lambda_J}\mid D].
\]
Convexity gives \eqref{eq:selector}, and the two special cases follow by bounding the conditional expectation.
\end{proof}

As an application, allow block $i$ to have size $r_i\ge2$ and a permutation-invariant distribution, with probability $a_i\in(0,1)$ of being nonempty. Blocks are independent; within a block the bits need not be independent. Let $F$ require that all blocks are nonempty and let $G\ge F$ be a monotone DNF with $s$ terms. Write $\mu$ for the product law of the original blocks. Under independent conditional sampling of nonempty blocks, the marks are independent and uniform in their respective blocks. Erasing block $i$ with probability $1-a_i$ restores the original law. If $I$ is the block set of the selected term on the marks and $z_i=\Prb(i\in I)$, the selection and survival costs are $\sum_{i\in I}\log r_i$ and $\sum_{i\in I}\log(1/a_i)$, respectively. Lemma~\ref{lem:selector}, with $D$ the whole space, gives
\begin{equation}\label{eq:hetero}
 \sum_i z_i\log r_i\le\log s,\qquad
 -\log\mu(G)\le\sum_i z_i\log(1/a_i),\qquad 0\le z_i\le1.
\end{equation}
To maximize the rightmost sum under the budget inequality, fill the blocks in decreasing order of $\log(1/a_i)/\log r_i$. A fraction of a block may be used at the last step. Indeed, transferring a positive amount of budget from a smaller ratio to a larger unfilled one cannot decrease the objective. This produces a bound at every budget, and it is sharp when the budget equals the sum of the costs of an initial segment of the ordered blocks: require nonemptiness on exactly that segment. Its size is the product of the included $r_i$ and its measure the product of the included $a_i$. Ties in the ratios do not affect the bound.

\section{Stability: nearly optimal formulas}\label{sec:stability}
Return to the uniform-bit family. For a subset $B$ of the block indices write $F_B$ for the conjunction of the nonemptiness indicators of the blocks in $B$.

\begin{theorem}\label{thm:stability}
Suppose $0\le j\le w$, $j$ integral, and $G\ge F$ is a monotone DNF of size at most $r^j$ with $\mu(G)=a^j+\delta$. There is a fixed $j$-element block set $B$ such that
\[
 \Prb(G\ne F_B)\le (1+48a^{1-w})\delta.
\]
In particular the optimal functions at size $r^j$ are exactly the functions $F_B$, up to block permutation. For $w=2^r$, the coefficient is bounded independently of $r$.
\end{theorem}
\begin{proof}
Set $q=1-a$. On the same independent nonempty blocks $X$, draw two conditionally independent sets of marks, $T$ and $T'$. Let $I=I(T)$ and $I'=I(T')$ be the block sets of the terms selected on those marks. Use a common erasure outcome for both. By inclusion--exclusion, the probability that at least one of the two selected terms has all its blocks surviving is $\E[a^{|I|}+a^{|I'|}-a^{|I\cup I'|}]$. Such survival implies $G(Y)=1$. By the single-mark argument, $\E a^{|I|}=\E a^{|I'|}\ge a^j$. It follows that
\begin{align}
 \delta&\ge \tfrac12\E\big[a^{|I|}+a^{|I'|}-2a^{|I\cup I'|}\big]\notag\\
 &\ge \tfrac12 q a^{w-1}\E|I\triangle I'|.\label{eq:diff}
\end{align}
The second inequality sums the differences $a^t-a^{t+1}\ge qa^{w-1}$ between each cardinality and $|I\cup I'|$.

We next compare the two coupled marks with independent marks. In one block, let $K_0$ be the number of ones in $X$. Given the first mark, the distribution of $K_0$ is unchanged: for every fixed $K_0$, each possible first mark has probability $1/r$. The transition matrix from the first mark to the second has constant diagonal entry $d_0=\E[1/K_0]$ and equal off-diagonal entries by symmetry. Since $\Prb(K_0=1)=r/(2^r-1)\le2/3$ and $1/K_0\le1/2$ otherwise, we have $d_0\le5/6$. Also $d_0\ge1/r$. This matrix fixes constant functions and multiplies each mean-zero function on the $r$ positions by
\[
 \lambda_0=d_0-\frac{1-d_0}{r-1}=\frac{rd_0-1}{r-1}\in[0,5/6].
\]
Take an orthonormal basis consisting of the constant function and mean-zero functions of one mark under the uniform law. The products of these basis functions constitute an orthonormal basis on all $w$ marks, since the marks are independent and there are $r^w$ products. Under the transition from $T$ to $T'$, a product with $m$ nonconstant factors has eigenvalue $\lambda_0^m$. For an arbitrary real-valued function $u$ of the marks, expand in this basis. Each nonconstant coefficient contributes twice its square times $1-\lambda_0^m$ to $\E(u(T)-u(T'))^2$ and twice its square to $\E(u(T)-u(\widetilde T))^2$, where $\widetilde T$ is completely independent. Therefore
\[
 \E(u(T)-u(T'))^2
 \ge \tfrac16 \E(u(T)-u(\widetilde T))^2.
\]
Apply this inequality to the indicator of each block's membership in $I$ and sum over blocks. Averaging over $\widetilde T$, we find a deterministic set $B_0$ for which
\[
 D_0=\E|I\triangle B_0|\le
 6\E|I\triangle I'|\le \frac{12\delta}{qa^{w-1}}.
\]
Since \eqref{eq:budget} gives $\E|I|\le j$, we have $|B_0|-j\le D_0$. If $B_0$ is too large, remove $|B_0|-j$ elements; if too small, enlarge it to size $j$. The resulting $B$ satisfies $\E|I\setminus B|\le2D_0$.

For $F_B(Y)$ to hold while $G(Y)$ fails, an erased block must belong to $I\setminus B$: all the blocks of $B$ survived, and survival of all of $I$ suffices for $G$. The erasures are independent of the selected marks, so a union bound gives $\Prb(F_B=1,G=0)\le 2qD_0$. Since $\mu(F_B)=a^j$, the symmetric difference has measure
\[
 \Prb(G\ne F_B)=\delta+2\Prb(F_B=1,G=0)
 \le (1+48a^{1-w})\delta.
\]
This gives exact equality as a special case. When $w=2^r$, $a^{1-w}$ remains bounded.
\end{proof}

\section{Symmetric families of minimal positive sets}\label{sec:symmetry}

When each block is true if it contains at least one bit, we could restore the uniform measure by deleting a whole block on failure. For a block requiring a larger set of bits, this would lose more information than necessary. We instead choose a minimal positive set requiring as few additions to the uniform input as possible.

Let $\mathcal T$ be a nonempty family of $k$-element subsets of a finite set $V$, where $k\ge1$. Identify a Boolean input with its set of ones and define
\[
 H(X)=\mathbf 1_{\{\exists\, T\in\mathcal T:\ T\subseteq X\}}.
\]
The members of $\mathcal T$ are the minimal positive sets of $H$.
Suppose a group of permutations of $V$ preserving $\mathcal T$ acts transitively on the pairs $(T,x)$ with $T\in\mathcal T$ and $x\in T$. In particular it acts transitively on $\mathcal T$. Let $X$ be uniform on the subsets of $V$, and let
\begin{equation}\label{eq:repair}
 q=\Prb(H(X)=0),\qquad a=1-q,\qquad
 d=\E\big[k-\max_{T\in\mathcal T}|T\cap X|\big].
\end{equation}
The quantity $d$ is the expected number of bits that must be added to make a block positive. For a uniformly chosen member $T$ of $\mathcal T$ define the spread parameter in logarithmic form by
\begin{equation}\label{eq:spread}
 \gamma=\min_{\substack{\varnothing\ne A\subseteq V\\
                       \Prb(A\subseteq T)>0}}
       \frac{-\log\Prb(A\subseteq T)}{|A|}.
\end{equation}
Thus every set of $j$ coordinates is contained in the random $T$ with probability at most $e^{-\gamma j}$. We assume $\gamma>0$ and $d<1$. The latter restricts the amount of repair: in particular it allows each selected set to survive with positive probability in the argument below. The expected overlap in \eqref{eq:repair} is the statistic studied by Talagrand \cite[Conjecture~8.4]{Talagrand}, and more recently by Pham \cite[Theorems~1.4 and~1.7]{Pham} in connection with rounding fractional covers.

Form $F_N$ as the conjunction of $N$ copies of $H$ on disjoint sets of variables, with $N\ge1$. Its canonical DNF consisting of minimal positive sets has width $W=Nk$, and $\mu(F_N)=a^N$. For $a^N\le u<1$ write $S_N(u)$ for the minimum number of terms of a monotone DNF $G\ge F_N$ with $\mu(G)\le u$.

\begin{theorem}\label{thm:symmetric}
Under the preceding symmetry and parameter assumptions,
\begin{equation}\label{eq:symmetric}
 \frac{k\gamma\log(1/u)}{-\log(1-d)}
 \ \le\ \log S_N(u)
 \ \le\
 \left\lceil\frac{\log(1/u)}{-\log(1-q)}\right\rceil
 \log|\mathcal T|.
\end{equation}
Both inequalities hold also if the width of $G$ is restricted to $W$.
\end{theorem}
\begin{proof}
In a single block, choose $X$ uniformly and then choose $T$ uniformly among the members of $\mathcal T$ maximizing $|T\cap X|$. This joint distribution is invariant under the given group. Consequently the marginal law of $T$ is uniform on $\mathcal T$, and $\Prb(x\notin X\mid T)$ is constant over all pairs $(T,x)$ with $x\in T$. Summing over the $k$ elements of $T$ and averaging over $T$ shows that this common conditional probability is exactly
\begin{equation}\label{eq:conditional-miss}
 \Prb(x\notin X\mid T)=d/k \qquad (x\in T).
\end{equation}
Notice that this equality holds for every chosen set $T$, not only after averaging over sets containing $x$.

Generate independent such pairs $(X_i,T_i)$, for $1\le i\le N$. The input with ones precisely in the union of the $T_i$ satisfies $F_N$, so choose the first satisfied term of $G$ on this input. Write $j_i$ for the number of literals of the selected term from block $i$. The probability of selecting any particular term with specified numbers $j_i$ is at most $\prod_i e^{-\gamma j_i}$, since its literals must be contained in the independent $T_i$. For $s$ terms, summing as in Lemma~\ref{lem:selector} gives
\[
 \E\sum_i j_i\le\frac{\log s}{\gamma}.
\]
Conditional on the entire vector of the $T_i$, the blocks $X_i$ remain independent, and the chosen term is fixed. By \eqref{eq:conditional-miss} and the union bound, its literals in block $i$ all belong to $X_i$ with probability at least $1-j_i d/k$. As $0\le j_i\le k$, the weighted arithmetic-geometric mean inequality gives
\[
 1-\frac{j_i}{k}d\ge (1-d)^{j_i/k}.
\]
Multiplying these conditional probabilities and then averaging, we obtain
\[
 \mu(G)\ge \E(1-d)^{\sum_i j_i/k}
 \ge (1-d)^{\E\sum_i j_i/k}
 \ge (1-d)^{\log s/(k\gamma)}.
\]
The last two inequalities follow from convexity and monotone decrease of the exponential function with base $1-d$. The $X_i$ are exactly independent uniform inputs, so this is a lower bound on the required measure; taking logarithms yields the first inequality.

For the upper bound, put $j=\lceil\log(1/u)/(-\log a)\rceil\le N$. Requiring that just $j$ fixed blocks satisfy $H$ gives measure $a^j\le u$. Distributing the conjunction yields $|\mathcal T|^j$ terms of width $jk\le W$.
\end{proof}

For example, when $\mathcal T$ contains all singletons in an $r$-element block, the parameters are $k=1$, $d=q=2^{-r}$ and $\gamma=\log r$. The lower bound in Theorem~\ref{thm:symmetric} then recovers exactly the lower bound of Theorem~\ref{thm:main}. When $\mathcal T$ contains larger sets, it is possible that some coordinates are missing but most of the selected term remains present. The factor $1/k$ in \eqref{eq:conditional-miss} accounts for this effect.

For comparison, a bound on upper DNF size can also be obtained by independently thinning a random member of a spread family. A theorem of Fang and Wang \cite[Theorem~1.2]{FangWang} states that a random subset obtained by retaining elements of a $\rho$-spread set independently with probability $v$ is stochastically dominated by the Bernoulli-$p$ measure if $v\rho(1-p)\le p(1-v)$. Here $\rho$-spread means $\Prb(A\subseteq T)\le\rho^{|A|}$ for every set $A$. Related comparisons of spread measures and their thinnings appear in Li \cite[Theorem~1.19]{LiSpread} and Park and Talagrand \cite[Theorem~2.1]{ParkTalagrand}. In our setting we can take $\rho=e^{-\gamma}$ and $v=1/(1+\rho)$ at $p=1/2$. The product of the uniform choices $T_i$ is $\rho$-spread, and the selected term survives independent thinning with probability $v^{\sum_i j_i}$. Jensen's inequality and stochastic domination therefore give
\[
 \mu(G)\ge v^{\log s/\gamma},
 \qquad
 \log S_N(u)\ge\frac{\gamma\log(1/u)}{\log(1+e^{-\gamma})}.
\]
This comparison does not require our incidence symmetry, but it depends only on spread. For nonempty blocks, for instance, the independent thinning loss is of order $1/r$, whereas the actual failure probability is $2^{-r}$. The dependent coupling in the proof replaces the thinning probability by the actual conditional losses in \eqref{eq:conditional-miss}.

Different symmetric families may be used in different disjoint blocks. If the parameters in block $i$ are $k_i,\gamma_i,d_i,q_i$ with $d_i<1$, define $z_i=\E j_i/k_i$ by the same selection procedure. The argument gives
\begin{equation}\label{eq:hetero-symmetric}
 \sum_i k_i\gamma_i z_i\le \log s,\qquad
 -\log\mu(G)\le\sum_i[-\log(1-d_i)]z_i,\qquad 0\le z_i\le1.
\end{equation}
An upper bound with actual whole-block choices is obtained by selecting any set of blocks with total $-\log(1-q_i)$ at least $\log(1/u)$; its logarithmic size is the sum of $\log|\mathcal T_i|$ over those blocks. The inequalities \eqref{eq:hetero-symmetric} allow fractional choices, while this construction makes integral choices.

\subsection{A sharp limiting law}

The difference between the two bounds in \eqref{eq:symmetric} is governed by how many bits need to be added to a failing block and by how closely $\gamma$ approximates the logarithmic size of the family per element.

\begin{corollary}\label{cor:limit-symmetric}
For a sequence of families in Theorem~\ref{thm:symmetric}, suppose
\[
 q\to0,\quad d/q\to1,\quad
 \frac{\log|\mathcal T|}{k\gamma}\to1,\quad
 \frac{\log(1/u)}q\to\infty .
\]
Then, with $N$ and $W=Nk$ allowed to vary,
\begin{equation}\label{eq:sharp-symmetric}
 \log S_N(u)=(1+o(1))\,\frac{k\gamma\log(1/u)}q .
\end{equation}
Fix an error $0<\varepsilon<1$ and take $u=a^N+\varepsilon$ when it is less than one (otherwise the constant true term suffices). If $Nq\to c$ for $0<c<\infty$ and $\varepsilon<1-e^{-c}$, compression to size $\exp(O(W))$ along the sequence is possible if and only if $\gamma=O(1)$. If $Nq\to\infty$, it is possible if and only if $\gamma/(Nq)=O(1)$. If $Nq\to0$, the constant true term eventually suffices.
\end{corollary}
\begin{proof}
Since $-\log(1-d)\sim d\sim q\sim-\log(1-q)$, the ceiling in \eqref{eq:symmetric} contributes a relative $o(1)$ by the last hypothesis on $u$. The two bounds give \eqref{eq:sharp-symmetric}. Divide by $W$ to get
\[
 \frac{\log S_N(u)}W=(1+o(1))\frac{\gamma\log(1/u)}{Nq}.
\]
When $Nq$ tends to a finite positive $c$, we have $a^N\to e^{-c}$, so in the indicated error range $\log(1/u)$ tends to a positive constant. When $Nq\to\infty$, it tends to $\log(1/\varepsilon)>0$. In both cases the hypothesis on $\log(1/u)/q$ holds. Finally $Nq\to0$ implies $1-a^N\le Nq\to0$, and the constant true term is within the allowed error.
\end{proof}

The limiting law uses both assumptions $d/q\to1$ and $\log|\mathcal T|/(k\gamma)\to1$; in particular it is not a classification of arbitrary products. Even transitivity of the minimal positive sets alone would not give \eqref{eq:conditional-miss}. For example, the sets $\{x_0,x_i\}$ for $i=1,\ldots,R$ are transitive, but every set contains $x_0$. Here $\gamma=0$, and the single term $x_0$ is a good upper approximation for large $R$ regardless of the number of minimal positive sets.

\subsection{Threshold blocks}\label{sec:thresholds}

Consider the function which accepts at least $k$ of $R$ fair bits, with $\mathcal T$ consisting of all $k$-subsets of $[R]$. The symmetric group acts transitively on incidences. For a specified $j$-set, the containment probability in a uniform $T$ is
\[
 \prod_{\ell=0}^{j-1}\frac{k-\ell}{R-\ell}\le (k/R)^j.
\]
Equality for $j=1$ gives $\gamma=\log(R/k)$. The exact expansion has $\binom Rk$ terms. If $k=o(R)$ as $R\to\infty$, then
\[
 k\log(R/k)\le\log\binom Rk\le k\log(eR/k),
\]
so the logarithmic size condition in Corollary~\ref{cor:limit-symmetric} holds.

Let $Z$ be binomial with parameters $R$ and $1/2$. Then $q=\Prb(Z<k)\to0$ by Chebyshev's inequality, and the nearest-set deficit is $(k-Z)_+$. For $1\le \ell\le k-1$,
\[
 \frac{\Prb(Z=\ell-1)}{\Prb(Z=\ell)}
 =\frac{\ell}{R-\ell+1}\le \theta,\qquad
 \theta=\frac{k-1}{R-k+2}\to0.
\]
Consequently successive tails of $k-1-Z$, conditional on $Z<k$, decrease by a factor of at most $\theta$: sum the displayed inequality over the terms corresponding to each tail. Hence
\[
 1\le \E[k-Z\mid Z<k]\le1+\sum_{\ell\ge1}\theta^\ell
 =\frac1{1-\theta}.
\]
The same conclusion is immediate when $k=1$. This proves $d/q\to1$.

With $N=\lfloor1/q\rfloor$, we have $a^N\to e^{-1}$, so for fixed $0<\tau<1$ the target $u=e^{-\tau}$ is eventually feasible. Corollary~\ref{cor:limit-symmetric} now yields
\begin{equation}\label{eq:threshold-rate}
 \log S_N(e^{-\tau})=(\tau+o(1))W\log(R/k),\qquad W=Nk.
\end{equation}
For fixed additive error $0<\varepsilon<1-e^{-1}$ the leading coefficient is instead $\tau=-\log(e^{-1}+\varepsilon)$, by applying that corollary directly to $a^N+\varepsilon$. The scale can differ substantially from the nonempty-block example: $k=\lfloor R/\log R\rfloor$ gives a factor $\log\log R$ in \eqref{eq:threshold-rate}. If $R/k$ stays bounded, the exact representation itself has at most $\exp(O(W))$ terms. Thus along sequences with $R\to\infty$ and $N=\lfloor1/q\rfloor$, exponential-in-width compression at the stated fixed error is possible exactly when $R/k=O(1)$: if the ratio is unbounded, restrict to a subsequence along which it diverges and use \eqref{eq:threshold-rate}.

More generally, suppose a block consists of $R$ disjoint cells, each the disjunction of $m$ fair bits, and the block is positive if at least $k$ cells are nonempty. Minimal positive sets choose one position in each of $k$ distinct cells; the incidence action is transitive, $\gamma=\log(Rm/k)$, and $|\mathcal T|=\binom Rk m^k$. The number of nonempty cells is binomial with parameter $p=1-2^{-m}$. A failed block can be made positive by adding one bit in each missing cell, and no fewer bits suffice. The same tail argument with ratio at most $(k-1)(1-p)/((R-k+2)p)$ proves the analogue of \eqref{eq:threshold-rate} with $\log(Rm/k)$ for $N=\lfloor1/q\rfloor$ at each fixed $0<\tau<1$ whenever $q\to0$, that ratio tends to zero, and $\log(Rm/k)\to\infty$.

\subsection{Perfect-matching blocks}\label{sec:matching}

Let the variables be the edges of the complete bipartite graph $K_{r,r}$, and let $\mathcal T$ be the family of perfect matchings. The minimal positive sets genuinely overlap, and each contains $k=r$ edges. Independent permutations of the two vertex classes act transitively on incidences. For $j$ specified edges forming a partial matching, the fraction of perfect matchings containing them is $(r-j)!/r!$ (the count used, for example, in Cavalar et al.\ \cite[Claim~2]{Matching}); a set of incompatible edges has probability zero. The negative logarithm per prescribed edge is the average of the first $j$ numbers in the decreasing sequence $\log r,\log(r-1),\ldots,\log1$. The minimum occurs at $j=r$, so
\[
 \gamma=\frac{\log(r!)}r=\log r-1+o(1),\qquad
 \log|\mathcal T|=r\gamma.
\]
The circuit lower bounds in \cite{Matching} use a different, exact computation problem and special negative inputs; we use only the matching containment count.

For the fair random bipartite graph $X$, let $\nu(X)$ be its maximum matching size. Every matching of $X$ extends to a perfect matching in $K_{r,r}$ by pairing the remaining vertices, so the maximum intersection of $X$ with a perfect matching has size $\nu(X)$. Thus $d=\E D$, where $D=r-\nu(X)$. We show
\begin{equation}\label{eq:matching-deficit}
 q=\Prb(D\ge1)\sim 2r2^{-r},\qquad d\sim q .
\end{equation}
The familiar isolated-vertex obstruction to a perfect matching plays a role here, as in the classical random-matrix work of Erd\H{o}s and R\'enyi \cite{ERmatrix}. We need the stronger fact that failures with deficit two or more contribute negligibly to the expectation at edge probability $1/2$.

By Hall's theorem, $D\ge1$ holds if and only if there is an empty rectangle of edges between vertex subsets of sizes $s,t$ with $s+t=r+1$. Indeed, a left set with fewer neighbors than its size has a complementary right set with at least $r+1-s$ vertices and no edges to the left set. Conversely such a rectangle forces a Hall failure. The rectangles with $\min(s,t)=1$ are isolated vertices. The sum of their probabilities is $2r2^{-r}$, and the total contribution of all pairwise intersections is $O(r^2 2^{-(2r-1)})$. Bonferroni's inequalities show that the probability of any isolated vertex is $(1+o(1))2r2^{-r}$.

Write $u_0=\min(s,t)$. When $u_0=2$ the number of rectangles is at most $2r^3$, each with probability $2^{-2(r-1)}$. When $u_0\ge3$, there are at most $2r^{2u_0-1}$ choices for each $u_0$, and the area is at least $u_0(r+1)/2$. The resulting sum is bounded by
\[
 2\sum_{u_0\ge3}r^{2u_0-1}2^{-u_0(r+1)/2}
 =O(r^5 2^{-3(r+1)/2})=o(r2^{-r}),
\]
since the ratio $r^2 2^{-(r+1)/2}$ tends to zero. This proves the first assertion of \eqref{eq:matching-deficit}.

If $D\ge2$, no matching covers $r-1$ left vertices. Applying Hall's theorem after adjoining one universal right vertex shows that there is an empty rectangle with $s+t=r+2$. Now $u_0=\min(s,t)\ge2$. For $u_0=2$ there are at most $2r^2$ choices, with area $2r$; for $u_0=3$ there are at most $2r^4$ choices, with area $3(r-1)$. For $u_0\ge4$ there are at most $2r^{2u_0-2}$ choices for each $u_0$ and area at least $u_0(r+2)/2$. Summing gives
\[
 \Prb(D\ge2)\le 2r^2 2^{-2r}+2r^4 2^{-3(r-1)}
       +2\sum_{u_0\ge4} r^{2u_0-2}2^{-u_0(r+2)/2}
 =O(r^6 2^{-2r}).
\]
Since $0\le d-q\le r\Prb(D\ge2)=o(q)$, this proves \eqref{eq:matching-deficit}.

For $N=\lfloor1/q\rfloor$ we have $W=Nr\sim2^{r-1}$. The hypotheses of Corollary~\ref{cor:limit-symmetric} hold, giving, for $0<\tau<1$,
\begin{equation}\label{eq:matching-rate}
 \log S_N(e^{-\tau})=(\tau+o(1))W\log r
                  =(\tau+o(1))W\log\log W.
\end{equation}
The fixed-error coefficient is again $-\log(e^{-1}+\varepsilon)$. On the other hand, if the number of copies is increased so that $Nq\to\infty$, the same corollary gives exponential-in-width compression at any fixed positive error precisely when $\log r/(Nq)=O(1)$. Both phenomena thus occur for products of the same overlapping local family; the number of failures at the uniform input relative to the spread cost determines the transition.

\section{Replacing variables by disjunctions}\label{sec:parallel}

We next allow an arbitrary dependence between the block conditions. Let $f$ be a nonzero monotone Boolean function on $N\ge1$ variables, and let $W$ be the largest size of its minimal positive sets. Form a new function on $Nr$ fair bits, with $r\ge2$, by the substitution
\begin{equation}\label{eq:or-extension}
 F(x)=f(B_1(x),\ldots,B_N(x)),\qquad
 B_i(x)=\bigvee_{j=1}^r x_{ij}.
\end{equation}
We again put $q=2^{-r}$ and $a=1-q$. We use $\mu_q$ for the biased measure on the base variables of $f$, independently one with probability $a$. The measure of $F$ on the uniform cube is therefore $\mu_q(f)$.

Every minimal positive set of $F$ consists of exactly one position in each block of some minimal positive set of $f$. To see this, a minimal positive input of $F$ cannot contain two ones in the same block, since one could be removed without affecting the block indicators. Nor can its active blocks strictly contain a smaller positive set of base variables. Conversely these conditions imply minimality. Hence the largest size is $W$, and the exact monotone DNF for $F$ has width $W$.

For $\varepsilon\ge0$, let $K_\varepsilon(f;q)$ be the least width of a monotone DNF $g\ge f$ satisfying $\mu_q(g)-\mu_q(f)\le\varepsilon$. Write $S_\varepsilon(F)$ for the least size of a monotone upper DNF for $F$ of uniform error at most $\varepsilon$. They are different minimization problems: $K_\varepsilon$ counts variables in a term rather than terms in a formula. Low-width approximation under biased measures has also been studied by Liu and Meng \cite[Theorem~1.2 and Remark~4.2]{LiuMeng}, including the high-bias obstruction furnished by the conjunction of all base variables. Standard width reduction for DNF approximation discards long terms, which can introduce false negatives (compare \cite{GMR,OW}). Here a random restriction to marks will preserve the upper condition before the lengths are bounded.

\begin{theorem}\label{thm:transfer}
For every $0<\delta<1$, the function in \eqref{eq:or-extension} satisfies
\begin{equation}\label{eq:transfer}
 \delta r^{K_{\varepsilon/(1-\delta)}(f;q)}
 \ \le\ S_\varepsilon(F)\
 \le\ \sum_{j=0}^{K_\varepsilon(f;q)}\binom Nj r^j
 \ \le\ 2^N r^{K_\varepsilon(f;q)} .
\end{equation}
These inequalities also hold for the minimum size with a width restriction of $W$.
\end{theorem}
\begin{proof}
For the upper bound take a formula on the base variables realizing width $K_\varepsilon(f;q)$. Substituting for each variable its disjunction of $r$ bits and distributing gives $r^j$ terms for each base term of length $j$. After removing repeated terms there are at most $\binom Nj$ base terms of length $j$, and the lifted function has exactly the biased error of the base formula. As the exact DNF of $f$ has width $W$, the least feasible width is at most $W$.

For the lower bound, let $G\ge F$ be a monotone DNF with $s$ terms and error at most $\varepsilon$. Choose a position independently and uniformly in each block; call the vector of marks $T$. For a subset $I\subseteq[N]$, let $T_I$ be the lifted input having exactly the marked position occupied in each block of $I$, and no ones in any other block. Define $g_T(I)=G(T_I)$. For every vector of marks we have $F(T_I)=f(I)$ for every $I$, so $g_T$ is always a pointwise upper approximation of $f$.

We now couple the marks to a uniform input. As in Section~\ref{sec:exact}, sample independent uniform nonempty blocks $X_i$ and choose a uniform occupied mark from each. Retain the blocks indexed by an independent $\mu_q$-distributed set $I$ and erase all other blocks, obtaining a uniform input $Y$. The marked input $T_I$ is contained in $Y$. Since $G$ is monotone,
\[
 g_T(I)\le G(Y),\qquad f(I)=F(Y).
\]
Taking expectation and using independence of $I$ and $T$ shows that
\[
 \E_T\big[\mu_q(g_T)-\mu_q(f)\big]\le\varepsilon.
\]
The error inside the expectation is nonnegative for every $T$.

A term of $G$ using two positions in a block disappears under the restriction to marks. A term with $\ell$ positions in distinct blocks survives with probability exactly $r^{-\ell}$; if it survives, it becomes a base term of length $\ell$. Put
\[
 k_0=\lfloor\log_r(s/\delta)\rfloor .
\]
The probability that any term of length greater than $k_0$ survives is at most $s r^{-k_0-1}<\delta$. Thus on an event of marks of probability greater than $1-\delta$, the formula for $g_T$ has width at most $k_0$. Its conditional mean error on this event is at most $\varepsilon/(1-\delta)$. Some such $T$ therefore gives an upper approximation of that width and error. Hence $K_{\varepsilon/(1-\delta)}(f;q)\le\log_r(s/\delta)$, as required.
\end{proof}

The choice of marks is a restriction of the entire base cube, so the upper property in this proof does not require any independence assumption about the minimal positive sets of $f$. Mild random restrictions also underlie the decision-list compression results of Lovett, Wu and Zhang \cite[Lemma~1.2]{LWZ}; in \eqref{eq:transfer} the restriction is chosen to preserve all base inputs, and the bias appears because the marked position comes from a uniform nonempty block.

In particular, along sequences with $r\to\infty$ for which $K_e(f;q)/N$ converges for every $e$ in some right neighbourhood of $\varepsilon$ (including $\varepsilon$), with limiting error profile continuous from the right at $\varepsilon$, the upper and lower bounds \eqref{eq:transfer} imply
\begin{equation}\label{eq:lim-transfer}
 \lim\frac{\log S_\varepsilon(F)}{N\log r}
 =\lim\frac{K_\varepsilon(f;q)}N .
\end{equation}
Indeed for fixed sufficiently small $\delta>0$ the lower bound uses the profile at $\varepsilon/(1-\delta)$; send $\delta\downarrow0$ after taking the limit. The factor $2^N$ in the upper bound has logarithm $o(N\log r)$. The same argument applies with a width restriction of $W$.

\subsection{The critical deletion scale}

In the regime $Nq\to\lambda>0$, the measure of $F$ is determined by the first few levels of the base function near the all-one input. This gives a general distinction between the errors at which the superexponential lower bound persists and those at which the constant true term is sufficient.

For each $j$ let $p_j(N)$ be the fraction of $j$-element sets $D\subseteq[N]$ such that $f([N]\setminus D)=0$. The set $D$ represents the variables whose blocks have been erased. Suppose $f$ varies with $N$, and that for each fixed $j$ the fractions $p_j(N)$ tend to a limit $p_j$ as $r\to\infty$, $N2^{-r}\to\lambda$ with $0<\lambda<\infty$. Define
\[
 Q=e^{-\lambda}\sum_{j=0}^\infty\frac{\lambda^j}{j!}p_j .
\]

\begin{corollary}\label{cor:critical}
In this regime $1-\mu(F)\to Q$. For every fixed $0\le\varepsilon<Q$,
\[
 W=\Theta(N),\qquad
 \log S_\varepsilon(F)=\Theta(W\log\log W).
\]
For fixed $\varepsilon>Q$, a one-term upper approximation exists for all sufficiently large $r$. The conclusion does not assert a general behavior at $\varepsilon=Q$. The bounds hold with or without the width restriction $W$.
\end{corollary}
\begin{proof}
Conditioning on the number of erased blocks, their set is uniform for each cardinality. Therefore
\[
 Q_N:=1-\mu(F)=\sum_{j=0}^N\Prb(\operatorname{Bin}(N,q)=j)p_j(N).
\]
For each fixed $j$ the binomial probability tends to $e^{-\lambda}\lambda^j/j!$. For indices larger than $J$, the sum is at most $Nq/(J+1)$ by Markov's inequality; the analogous bound holds for the Poisson tail. Taking the limit first for fixed $J$ and then $J\to\infty$ gives $Q_N\to Q$.

Since $f$ is nonzero and monotone, it accepts the all-one base input. Thus $F$ dominates the conjunction of all $N$ nonempty blocks, and any monotone upper approximation $G$ to $F$ also dominates that conjunction. By Theorem~\ref{thm:main}, for error at most $\varepsilon<Q$ and $s$ terms,
\begin{align*}
 \log s&\ge\frac{\log(1-Q_N+\varepsilon)}{\log(1-q)}\log r\\
       &=\big(-\log(1-Q+\varepsilon)+o(1)\big)q^{-1}\log r .
\end{align*}
The coefficient is positive; also $Q\le1-e^{-\lambda}<1$, since the full base input succeeds. The exact monotone expansion of $F$ contains at most $2^N r^W$ terms of width at most $W$. Applying the lower bound to that expansion and using $Nq\to\lambda$ shows that $W=\Omega(N)$, and $W\le N$ by definition. Hence the lower bound has order $W\log r$, and the exact expansion attains this order in its logarithmic size. Finally $r=\log_2 N+O(1)$, so $\log r=\log\log W+O(1)$. When $\varepsilon>Q$, the constant true term has error $Q_N<\varepsilon$ eventually.
\end{proof}

\section{Allowing one block to fail}\label{sec:widthprofile}

As an application of Theorem~\ref{thm:transfer}, take $f$ on $N\ge2$ base variables to be positive if at least $N-1$ of them are one. The lifted function then permits any single block to be empty. Its minterms overlap across different choices of the block that is omitted. We will find the exact limiting compression rate for every fixed error strictly between zero and the failure probability.

The width problem has a simple description in deletion coordinates: a term requiring a set of variables to be one accepts every deletion set contained in its complement. Since the upper formula must still accept every single deletion, the complements must cover all vertices. A smaller width corresponds to larger complements. To minimize measure one wants large complements that cover all vertices but generate as few subsets as possible. The following argument from Chakraborti and Loh \cite[Proposition~1.1 and proof of Theorem~1.4, Algorithm~2]{CL} minimizes all cardinality levels at once; the edge-counting case goes back at least to Dankelmann et al.\ \cite[Lemma~9]{Dankelmann}. We adapt their counting argument directly to subsets of covering sets. This avoids counting extra cliques that may occur in the graph formed by the union of their edges.

\begin{proposition}\label{prop:exact-width}
For integers $1\le B\le N$, write $N=hB+t$ with $0\le t<B$. Among monotone DNFs $g\ge f$ of width at most $N-B$, the exact minimum biased acceptance is
\begin{equation}\label{eq:widthprofile}
 U_N(B)=(h+1)a^{N-B}-a^{N-B+t}-(h-1)a^N .
\end{equation}
\end{proposition}
\begin{proof}
Let $\mathcal C$ be the family of complements of the terms of $g$. Each set has at least $B$ elements, and $\bigcup_{C\in\mathcal C}C=[N]$, since any particular singleton must be an accepted deletion set. The accepted deletion sets are those contained in some $C\in\mathcal C$. Replace each set of more than $B$ elements by all of its $B$-subsets. Every singleton remains covered and the accepted deletion family can only shrink, so it suffices to give a lower bound for a covering family of $B$-sets.

Order the covering sets $C_1,\ldots,C_m$ arbitrarily, and let $d_i$ count the elements of $C_i$ that have not occurred in any earlier set. Then $0\le d_i\le B$ and $\sum_i d_i=N$. For each $j\ge1$, at least
\[
 \binom Bj-\binom{B-d_i}j
\]
new $j$-subsets occur in $C_i$: these are precisely the $j$-subsets using at least one newly covered element, and none could occur in an earlier set. We use the convention that $\binom{x}{j}=0$ for $x<j$. To minimize the sum of these contributions, note that for
$g_j(d)=\binom Bj-\binom{B-d}j$ the increments
\[
 g_j(d+1)-g_j(d)=\binom{B-d-1}{j-1}
\]
are nonincreasing in $d$. If two counts satisfy $0<d_i\le d_{i'}<B$, moving one unit from $d_i$ to $d_{i'}$ cannot increase their contribution. Repeating this operation until at most one count lies strictly between zero and $B$ preserves the total $N$; it must terminate since each move increases the sum of the squares of the counts. The resulting nonzero counts are $h$ copies of $B$ and, if $t>0$, one copy of $t$. Consequently at every level $j\ge1$ the number of accepted deletion sets is at least
\begin{equation}\label{eq:levelcount}
 (h+1)\binom Bj-\binom{B-t}j .
\end{equation}

These bounds are attained simultaneously. Partition $hB$ vertices into $h$ disjoint $B$-sets. If there are $t>0$ vertices left over, take one more set consisting of these vertices and $B-t$ vertices from one of the $h$ sets. Its new nonempty subsets are exactly those counted by the last difference of binomial coefficients. Take the complements of these covering sets as the terms of $g$. Every singleton deletion and the empty deletion are accepted, so the formula is upper and has width $N-B$.

A deletion set of size $j$ has biased probability $q^j a^{N-j}$. The empty set is counted once. Summing the optimal counts \eqref{eq:levelcount} with these weights yields
\[
 a^N+(h+1)(a^{N-B}-a^N)-(a^{N-B+t}-a^N)
 =U_N(B).
\]
This also covers $t=0$, when the last difference in \eqref{eq:levelcount} is zero after the $h$ full contributions.
\end{proof}

For example, for $N=5$ and $B=2$ take complements $\{1,2\},\{3,4\},\{1,5\}$. A monotone upper approximation of width three is obtained by taking the three corresponding terms. Its accepted deletion sets are the empty set, all five singletons and three pairs. These counts attain \eqref{eq:levelcount}. When $B$ divides $N$, \eqref{eq:widthprofile} reduces to $h a^{N-B}-(h-1)a^N$; the extra overlapping set accounts for the intervening widths.

\subsection{The fixed-error exponent}

Assume now $N2^{-r}\to\lambda$ with $0<\lambda<\infty$. The measure of the base function tends to
\[
 m_\lambda=\lim (a^N+Nqa^{N-1})=e^{-\lambda}(1+\lambda).
\]
For $0<\beta\le1$ define
\begin{equation}\label{eq:continuous-widthprofile}
 U(\beta)= e^{-\lambda}
 \left[(h+1)e^{\lambda\beta}
       -e^{\lambda((h+1)\beta-1)}-h+1\right],
 \qquad h=\lfloor1/\beta\rfloor ,
\end{equation}
and set $U(0)=m_\lambda$. This is the limiting optimal acceptance from Proposition~\ref{prop:exact-width} at complement fraction $B/N\to\beta$.

\begin{theorem}\label{thm:one-failure}
For every fixed $0<\varepsilon<1-m_\lambda$ there is a unique $\beta_*\in(0,1)$ satisfying $U(\beta_*)=m_\lambda+\varepsilon$. For the function $F$ requiring at least $N-1$ nonempty $r$-bit blocks,
\begin{equation}\label{eq:one-failure-rate}
 \lim_{r\to\infty}\frac{\log S_\varepsilon(F)}{N\log r}
 =1-\beta_* .
\end{equation}
The same limit holds if the upper DNF is required to have width at most $N-1$.
\end{theorem}
\begin{proof}
If $B/N\to\beta>0$ and $1/\beta$ is not an integer, eventually $h=\lfloor1/\beta\rfloor$ in \eqref{eq:widthprofile}. Since $a^{-B}\to e^{\lambda\beta}$ and $a^{-(B-t)}\to e^{\lambda((h+1)\beta-1)}$, that formula gives \eqref{eq:continuous-widthprofile}. At a reciprocal integer the floor may vary between two consecutive values; the two expressions agree because one gives zero remainder and the other gives limiting remainder $B$, so the limit still holds. More explicitly, at $\beta=1/h$, the expressions with quotient $h$ and with quotient $h-1$ both equal $e^{-\lambda}(h e^{\lambda/h}-h+1)$.

At $\beta=0$ the formula for $U$ is continuous: $h\beta\to1$, $e^{\lambda\beta}=1+\lambda\beta+O(\beta^2)$, and $0\le(h+1)\beta-1\le\beta$. The same limit holds along any finite sequence $B/N\to0$. Indeed $Bq\to0$, and rewriting \eqref{eq:widthprofile} gives
\[
 U_N(B)=a^N[1+(h+1)(a^{-B}-1)-(a^{-(B-t)}-1)].
\]
Use $a^{-B}=1+Bq+O((Bq)^2+Bq^2)$; multiplying the error by $h+1=O(N/B)$ gives $o(1)$ because $Nq$ is bounded and $Bq\to0$. Also $hBq\to\lambda$ and the last difference tends to zero. This proves convergence to $m_\lambda$ even when $B$ remains bounded.

On every open interval $1/(h+1)<\beta<1/h$, differentiating \eqref{eq:continuous-widthprofile} yields
\[
 U'(\beta)=e^{-\lambda}(h+1)\lambda
   \big(e^{\lambda\beta}-e^{\lambda((h+1)\beta-1)}\big)>0,
\]
because $h\beta<1$. Thus the continuous function $U$ is strictly increasing on $[0,1]$ and has endpoint values $m_\lambda$ and $1$. This proves the asserted uniqueness.

For each fixed $\varepsilon$ in the given interval, the allowable base acceptance $\mu_q(f)+\varepsilon$ tends to $m_\lambda+\varepsilon$. If $0<\beta<\beta_*$, taking $B$ to be an integer nearest to $\beta N$ gives an upper approximation of width $N-B$ with error at most $\varepsilon$ for large $r$, by \eqref{eq:widthprofile}. Thus $\limsup K_\varepsilon(f;q)/N\le1-\beta$. Conversely if $\beta_*<\beta<1$, at such a choice of $B$ the exact optimal acceptance exceeds the allowed target for large $r$. No upper formula of width at most $N-B$ is feasible, so $\liminf K_\varepsilon(f;q)/N\ge1-\beta$. Letting $\beta$ approach $\beta_*$ from below and from above proves convergence of the base width ratio to $1-\beta_*$. As the inverse of the continuous strictly increasing function $U$ is continuous, \eqref{eq:lim-transfer} applies and yields \eqref{eq:one-failure-rate}.
\end{proof}

At the points $\beta_*=1/h$ this rate is $1-1/h$, corresponding to partitioning all the blocks into $h$ nearly equal sets of admissible deletions. The formula \eqref{eq:continuous-widthprofile} also determines the rate between those points. The leading exponent is controlled by the geometry of accepted deletion sets, rather than by selecting independent local conditions to keep.

\subsection{Two connectivity examples}\label{sec:reliability}

The critical-scale result and the width-to-size transfer are useful when a base function has strongly overlapping minimal positive sets. We give two connectivity examples with different compression behavior. We use classical network reliability reductions \cite{Colbourn,BKK} and the restriction to small failed cuts in the spirit of Karger \cite[Theorems~2.9--2.10]{Karger}; our concern is the resulting term count of a pointwise upper formula.

Let a fixed connected loopless multigraph $C$ have at least one edge. Replace each edge $e$ by a path of length $L_e\ge2$ with new internal vertices disjoint from the other paths. Replace each bond of the resulting base graph by $r$ parallel edges; all lifted edges are independently present with probability $1/2$. The function $F$ indicates connectivity of the lifted graph, equivalently connectivity of the base with independent failed bonds of probability $q=2^{-r}$. Its minimal positive edge sets in the base are the spanning trees.

Suppose $qL_e\to\lambda_e>0$ for every $e$, and let $\Lambda=\sum_e\lambda_e$. No path may have two deleted bonds in a connected graph, because the portion between these failures contains an internal vertex. With at most one deleted bond per path, all internal vertices connect to an endpoint of their respective paths, and the base is connected precisely when the graph on original vertices using the fully intact paths is connected. The independent numbers of failed bonds on paths converge to independent Poisson variables with means $\lambda_e$. It follows that
\begin{equation}\label{eq:graph-reliability}
 \mu(F)\ \longrightarrow\
 e^{-\Lambda}\sum_{\substack{J\subseteq E(C)\\ C-J\ {\rm connected}}}
             \ \prod_{e\in J}\lambda_e .
\end{equation}
Indeed the summand for $J$ has one failure on each path indexed by $J$ and none elsewhere. For example, if $C$ has two vertices joined by three paths of equal lengths with $\Lambda=\lambda$, the limiting success probability is $e^{-\lambda}[(1+\lambda/3)^3-(\lambda/3)^3]$; any two paths may fail once, but at least one must be intact. This is a coupled global condition. We have $N=\sum_e L_e$ and $W=N-|E(C)|+|V(C)|-1\sim N$. The lower-bound argument of Corollary~\ref{cor:critical}, using this limit directly for $Q_N$, shows $\log S_\varepsilon(F)=\Theta(W\log\log W)$ for fixed errors strictly below the limiting failure probability. That failure probability is positive (two failed bonds on any chosen path suffice) and less than one (all paths may be intact).

For comparison, given an arbitrary nonzero monotone base function, let $\mathcal D$ consist of the minimal deletion sets on which it fails. Choose some of these cuts $\mathcal D_0$ and let $U=\bigcup_{D\in\mathcal D_0}D$. Define an upper function by setting all base variables outside $U$ equal to one. Failure of the resulting function is equivalent to containing a deleted cut \(D\in\mathcal D\) with $D\subseteq U$. In particular, it fails on every deletion containing a member of $\mathcal D_0$. Its additional acceptance mass is therefore at most
\[
 \Prb(\exists\,D\in\mathcal D\setminus\mathcal D_0:
             D\text{ is entirely deleted})
 \le\sum_{D\in\mathcal D\setminus\mathcal D_0} q^{|D|}.
\]
A better bound on this residual probability may be used instead of the union bound. The resulting upper function depends only on $|U|$ base variables, so its monotone expansion after substitution has at most $(1+r)^{|U|}$ terms. If the residual probability is at most $\varepsilon$ and $|U|\log(1+r)=O(W)$, this yields exponential-in-width compression.

For instance, use a complete graph on $M=h^2$ vertices with a path of $h=\lfloor\lambda2^r\rfloor$ bonds attached at one vertex ($\lambda>0$ fixed), and again replace every bond by $r$ parallel edges. Retain just the $h$ path bonds, which are bridges. The probability of core disconnection is at most
\[
 \sum_{j=1}^{\lfloor M/2\rfloor} M^j q^{jM/2}
 \le \frac{M q^{M/2}}{1-M q^{M/2}}=o(1),
\]
since any disconnected core has an empty cut with one side of size $j\le M/2$ and at least $jM/2$ crossing edges. Requiring only the $h$ nonempty path bonds is an upper DNF for connectivity, with error $o(1)$ and $r^h$ terms. Here $W=M+h-1$ and $h\log r=o(W)$. Meanwhile $\mu(F)\to e^{-\lambda}$ by independence of the core and path, so the two types of connectivity example can have comparable nontrivial measures but sharply different compression costs.

\section{The effect of negative literals}\label{sec:signed}
Set $w=2^r$ and let $r\to\infty$. Fix $0<\tau<1$ and consider upper DNFs $G$ for \eqref{eq:F} with $\mu(G)\le e^{-\tau}$. Write $s$ for the number of terms of $G$, and let $s_b$ denote the minimum size subject to at most $b=b(r)$ negative literals in each term. The nonnegative integer $b$ is allowed to vary arbitrarily with $r$. Define
\[
 \alpha_b=
 \begin{cases}
 0,& b\le r,\\
 1-2^{r/b-1},& b>r,
 \end{cases}
 \qquad
 m_b=\max\{1/r,\alpha_b\}.
\]

\begin{theorem}\label{thm:signed}
Both with a width limit of $w$ and without a width limit,
\begin{equation}\label{eq:neg}
 \log s_b=(\tau+o(1))w\log(1/m_b).
\end{equation}
In particular $b\le r$ requires $r^{(\tau+o(1))w}$ terms. If $b/r\to B\in(1,\infty)$, then
\[
 \frac{\log s_b}{w}\longrightarrow
 \tau\log\!\left(\frac{1}{1-2^{1/B-1}}\right).
\]
For unrestricted negation the limit is $\tau\log2$.
\end{theorem}

The statement includes a fixed-error requirement $\mu(G)-\mu(F)\le\varepsilon$, for $0<\varepsilon<1-e^{-1}$, by taking $\tau=-\log(e^{-1}+\varepsilon)$. Indeed $\mu(F)=a^w\to e^{-1}$, so for any sufficiently small fixed $\eta>0$ the varying target $a^w+\varepsilon$ lies between $e^{-(\tau+\eta)}$ and $e^{-(\tau-\eta)}$ for all sufficiently large $r$. Monotonicity in the target and then $\eta\downarrow0$ give the same leading order.

Why does $\alpha_b$ arise? In the monotone argument, a term selected on the marks remains true when all the other ones in the nonempty blocks are restored. Negative literals can invalidate that term. We instead start with a positive input of a somewhat larger density, revealing as few extra ones as possible until a selected term has been verified. If an unrevealed bit has conditional probability $z$ of being zero, the chance that at most $b$ negative tests succeed is at least $z^b$. We will allow a number of attempts slightly smaller than $w$; we therefore want $wz^b$ to be large. In the coupling below the zero probability is $z=1/(2(1-\alpha))$ when each initial bit is marked with probability $\alpha$ before conditioning. The equation $wz^b=1$ gives $\alpha_b$ for $b>r$. For the matching construction the same parameters control the cost of testing for zeros on sparse inputs.

\subsection{Lower bound for bounded budget-to-width ratios}
We first work along a sequence for which $b/r$ is bounded. Put $\alpha=\alpha_b+6\log r/r$. Eventually $0<\alpha<1/2$. Generate independent pairs of bits $U\le X$ as follows: $U$ is one with probability $\alpha$; if $U=1$ then $X=1$, while if $U=0$ then $X$ is zero with probability
\[
 z=\frac{1}{2(1-\alpha)}.
\]
Thus $X$ is fair. In each block condition the pairs on the event that $X$ is nonempty, independently of the other blocks. Reveal $U$; if it is empty in a block, choose an independent uniformly random ordering of that block and inspect $X$ until the first one is found, including the preceding zeros. Add just that one to $U$. Let $V$ be the input formed by the known ones. It is positive for $F$ and $V\le X$.

The blocks of $V$ are independent. For each specified position the probability that it belongs to $V$ is at most
\begin{equation}\label{eq:rho}
 \rho=\frac{\alpha+(1-\alpha)^r/r}{a}.
\end{equation}
The probability of $U$ containing that position, before conditioning, is $\alpha$. The probability of the second contribution, from adding one in an initially empty $U$ block, is at most $(1-\alpha)^r/r$ by symmetry. Conditioning costs the factor $1/a$. Moreover, given the entire revealed information, the remaining unrevealed bits of $X$ are independent with zero probability $z$. In a block where $U$ was nonempty, conditioning on $X$ nonempty added no restriction. In a block where a first one was found, the values of the preceding zeros and that one have been specified, and there is no restriction on the remaining bits. Independence continues to hold when individual bits are subsequently revealed adaptively given the full past.

Maintain the input consisting of every currently known one, and zeros elsewhere. It always dominates $V$ and hence satisfies $F$. Choose a term of $G$ satisfied by that input, according to a fixed ordering. Its positive literals are already verified in $X$. Examine its negative literals, skipping known zeros and stopping at the first newly found one. If no such one is found the term holds on $X$; otherwise add the newly found one to the maintained input and repeat. A chosen term has no negative literal at a known one. Since each new negative test succeeds with conditional probability $z$, the conditional probability that the attempt succeeds is at least $z^b$.

Let $L=\lfloor w/r^2\rfloor$. The probability of not succeeding within $L$ attempts is at most $(1-z^b)^L\le e^{-Lz^b}=o(1)$. To check the last estimate, when $b\le r$ we have $z^b\ge z^r\ge r^6/w$, using $-\log(1-\alpha)\ge\alpha$. When $b>r$, the value of $z^b$ at $\alpha_b$ is $1/w$. Raising $\alpha$ by $6\log r/r$ raises $\log(z^b)$ by at least $6b\log r/r\ge6\log r$.

Fix $0<\eta<\tau$ and put $k=\lfloor(\tau-\eta)w\rfloor$. Each unsuccessful attempt adds at most one new one, so a term selected during the first $L$ attempts uses positive literals drawn from $V$ and at most $L$ additional positions. For each fixed term with positives in at least $k$ distinct blocks, designate one of its positive positions in each of $k$ such blocks in advance. A necessary condition for selecting that term during those attempts is that at least $k-L$ of the designated positions were in $V$. By independence across blocks and \eqref{eq:rho}, the probability that this happens for any of the $s$ terms is at most
\begin{equation}\label{eq:union}
 s\binom{k}{L}\rho^{k-L}.
\end{equation}
Here $L<k$ eventually. The bound is over the original list of terms, with no conditioning on which term the adaptive procedure selects.

Independently erase each block of $X$ with probability $1/w$ to produce the uniform input $Y$. If a term holds on $X$, it remains true on $Y$ whenever all its positive blocks survive: erasure cannot destroy a true negative literal. Except on an event of probability at most $e^{-Lz^b}+\text{the bound in \eqref{eq:union}}$, the procedure has found a term true on $X$ with fewer than $k$ positive blocks. Thus
\[
 e^{-\tau}\ge\mu(G)\ge
 a^k\left(1-e^{-Lz^b}-s\binom{k}{L}\rho^{k-L}\right).
\]
Since $a^k\to e^{-(\tau-\eta)}>e^{-\tau}$, the expression \eqref{eq:union} is bounded below by a positive constant depending only on $\eta$, for all sufficiently large $r$. Taking logarithms yields
\begin{equation}\label{eq:lower}
 \log s\ge (k-L)\log(1/\rho)-\log\binom{k}{L}-O_\eta(1).
\end{equation}
We have $\log\binom{k}{L}\le L\log(ek/L)=o(w)$. If $m_b\ge(\log r)^2/r$, then $\rho=m_b(1+o(1))$ by \eqref{eq:rho}, since $\alpha_b=m_b$ in this case and the added density is $O(\log r/r)$. If $m_b<(\log r)^2/r$, then both $\log(1/\rho)$ and $\log(1/m_b)$ equal $\log r+O(\log\log r)$ (indeed $1/r\le m_b<(\log r)^2/r$ and, for large $r$, $6\log r/r\le\alpha\le2(\log r)^2/r$, so $\alpha/a\le\rho\le(\alpha+1/r)/a$). In either case their ratio tends to one. Dividing \eqref{eq:lower} by $w\log(1/m_b)$ and letting $\eta\downarrow0$ proves the required lower bound.

\subsection{Lower bound for larger budgets}
For a sequence with $b/r\to\infty$, the density used above need not be less than $1/2$. A simpler argument avoids that parameter. Sample $X$ as independent uniform nonempty blocks, and choose a true term directly on $X$. If a fixed term has positives in at least $k$ distinct blocks, the prescribed one position in each of $k$ blocks must be occupied. Each has conditional probability $1/(2a)$ of being occupied. Therefore the probability that any such term is true on $X$ is at most $s(2a)^{-k}$. On the complementary event the selected term has fewer than $k$ positive blocks, and erasure preserves it with probability at least $a^k$. As before,
\[
 e^{-\tau}\ge a^k(1-s(2a)^{-k}),
\]
so $\log s\ge k\log(2a)-O_\eta(1)$. Now $m_b\to1/2$; dividing by $w\log(1/m_b)$ and letting $\eta\downarrow0$ gives the lower bound. These two arguments give the lower bound for arbitrary sequences of budgets: from any subsequence choose a further subsequence on which $b/r$ converges in $[0,\infty]$. The first argument applies for any finite limit and the second for the infinite limit.

\subsection{Matching constructions}
Choose $\tau<\tau'<1$ and put $j=\lceil\tau'w\rceil$. We construct two collections of terms. The first uses positive literals only and checks one bit in each of the first $j$ blocks. Its total measure is at most $a^j$. The second uses negative literals only and accepts positive inputs with many sparse blocks; its measure will be $o(1)$. Such terms are allowed since the signed upper approximating function need not be monotone. Since $a^j\to e^{-\tau'}<e^{-\tau}$, the union has the required measure for sufficiently large $r$.

Write $n_0=wr$ for the number of bits and $h=\lceil w/(\log r)^2\rceil$. For a chosen $0<u<1/2$, call a block sparse if it has fewer than $ur$ ones. Consider a positive input with fewer than $h$ sparse blocks. A random transversal of the first $j$ blocks, choosing a position uniformly and independently in each, accepts this input with probability at least $u^j r^{-h}$. Indeed, each nonsparse block has occupied fraction at least $u$, and each sparse but nonempty block occupied fraction at least $1/r$. It follows that some list of
\begin{equation}\label{eq:positive}
 \left\lceil (n_0+1)u^{-j}r^h\right\rceil
\end{equation}
terms covers all such inputs. For independent random terms the probability of missing any given input is at most $e^{-(n_0+1)}$; multiplying by the number $2^{n_0}$ of inputs gives a bound less than one. The logarithm of \eqref{eq:positive} is at most $j\log(1/u)+o(w)$, because $h\log r=o(w)$ and $\log n_0=o(w)$.

To cover positive inputs with at least $h$ sparse blocks, take $t$ distinct blocks uniformly at random and distribute $b'$ negative tests among them as evenly as possible, where $b'\le\min(b,w)$. The positions within each chosen block are drawn uniformly without replacement, independently of the other blocks given the choice. The resulting term requires all tested bits to be zero. Set $\ell=\lceil b'/t\rceil$. If $t\le h/2$, $\ell<r$, and $1-u/(1-\ell/r)>0$, this term is satisfied by any given positive input of the second kind with probability at least
\begin{equation}\label{eq:negative}
 p_*=\left(\frac{h}{2w}\right)^t
     \left(1-\frac{u}{1-\ell/r}\right)^{b'}.
\end{equation}
The first factor is a lower bound for the probability of choosing only sparse blocks: at every draw there are at least $h-t$ sparse blocks remaining. In any such block, before each position is drawn, fewer than $ur$ remaining positions are ones, and at least $r-\ell$ positions remain. The second factor follows by multiplying the conditional probabilities of drawing zeros.

By the same union bound, there is a list of at most $\lceil(n_0+1)/p_*\rceil$ terms accepting every positive input of the second kind. Their total measure is at most this count times $2^{-b'}$, since the $b'$ tested bits are distinct. In particular their measure is $o(1)$ provided $b'\to\infty$ and
\begin{equation}\label{eq:condition}
 \frac{2^{b'}p_*}{n_0}\to\infty.
\end{equation}
We now choose parameters to achieve this with small size.

\paragraph{When $\alpha_br\le(\log r)^2$.}
No negative terms are needed. Use all $r^j$ transversals of the first $j$ blocks, attaining measure $a^j$. In this case $\log(1/m_b)\sim\log r$.

\paragraph{When $\alpha_b\to0$ and $\alpha_br>(\log r)^2$.}
We have $b>r$ and $b/r\to1$. Take $b'=b$, $t=8$, and $u=\alpha_b/4$. Eventually $b\le w$, $8\le h/2$, and $\ell/r\le1/2$. Hence the second base in \eqref{eq:negative} is at least $1-\alpha_b/2$. Using $[2(1-\alpha_b)]^b=w$ we obtain
\begin{align*}
 \log(2^b p_*/n_0)&\ge
 b\log\!\left(\frac{1-\alpha_b/2}{1-\alpha_b}\right)
       -\log r-8\log(2w/h)\\
 &\ge b\alpha_b/2-\log r-8\log(2w/h)\to\infty .
\end{align*}
The second inequality follows by integrating $1/(1-x)\ge1$ from $\alpha_b/2$ to $\alpha_b$. The last limit follows from $b\alpha_b>(\log r)^2$ and $\log(2w/h)=O(\log\log r)$. Thus \eqref{eq:condition} holds. The log-count of negative terms is $O(r)$, by \eqref{eq:negative} and $\log n_0=O(r)$; the positive terms have log-count at most $j\log(1/u)+o(w)$, where $\log(1/u)\sim\log(1/m_b)$.

\paragraph{When $b/r\to B\in(1,\infty)$.}
Let $\alpha_*=1-2^{1/B-1}$ and choose a fixed $0<u<\alpha_*$. Take $b'=b$ and $t=\lceil\sqrt r\rceil$. We have $\ell/r\to0$, $t\le h/2$, and $t\log(2w/h)=o(r)$. Consequently \eqref{eq:negative} gives
\[
 \log(2^b p_*/n_0)=
 r\big(B\log(2(1-u))-\log2+o(1)\big)\to\infty,
\]
since $2(1-u)>2^{1/B}$. The log-count of negative terms is again $O(r)$. For the positive terms the log-count is at most $j\log(1/u)+o(w)$. Letting $u\uparrow\alpha_*$ gives the upper bound with $\log(1/m_b)\to\log(1/\alpha_*)$.

\paragraph{When $b/r\to\infty$.}
For any fixed $B>1$, the preceding construction using budget $\lfloor Br\rfloor$ is allowed eventually. Sending $B\to\infty$ yields the factor $\log 2$ in the limiting log-size divided by $w$.

In every regime each positive term has width $j\le w$ and each negative term has width $b'\le w$. The logarithm of the sum of the two list sizes exceeds the larger logarithm by at most $\log2$. The case division is exhaustive in the subsequence sense: any subsequence has a further subsequence on which $b/r$ has a limit in $[0,\infty]$ and the first inequality $\alpha_br\le(\log r)^2$ either always holds or always fails. In the latter case a limit less than $1$ is impossible; limit $1$ is the second case, a finite larger limit the third, and infinity the fourth. The upper bound for arbitrary budget sequences now follows by contradiction on a subsequence, letting $\tau'\downarrow\tau$. Together with the lower bound this proves Theorem~\ref{thm:signed}.

\section{Fourier approximation}\label{sec:fourier}
Fourier concentration of DNFs is a classical problem going back to Mansour \cite{Mansour}, with sharper bounds in terms of the number of occurrences of each variable due to Lecomte and Tan \cite[Theorems~1 and~2]{LT}. The complement of \eqref{eq:F} is a read-once DNF with $w$ terms, meaning each variable occurs in only one term. Polynomial Fourier concentration in $w$ at fixed error already follows from the results of Klivans, Lee and Wan \cite[Section~3.1, Theorem~19]{KLW} (see also the read-once sandwiching polynomials of De et al.\ \cite[Section~3]{DETT}). We give a direct block calculation with an explicit tail, to contrast Fourier sparsity with the pointwise requirement of monotone upper compression. For each subset $S$ of bit positions let $\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$ be the corresponding Fourier character on the uniform cube. These characters form an orthonormal basis: a product of distinct bit signs has mean zero unless it is the empty product, and there are as many characters as points.

In a single block the nonemptiness indicator has constant coefficient $a$ and all other coefficients equal to $-2^{-r}$ (subtract the indicator of the zero block from the constant one). Its total squared Fourier mass is $a$ by Parseval. In the squared Fourier mass normalized to a probability distribution, the block contributes a nonconstant character with probability $1-a$. The coefficients of $F$ factor across blocks. Thus for $w=2^r$ the number of blocks contributing a nonconstant character under this normalized distribution is exactly binomial with parameters $w$ and $1/w$. The fraction of squared mass on characters involving at least $k$ blocks is at most
\[
 \binom{w}{k}w^{-k}\le \frac1{k!},
\]
by counting $k$-subsets of active blocks. Retaining the characters involving fewer than $k$ blocks keeps at most $\sum_{i<k}\binom wi(w-1)^i$ coefficients, a polynomial in $w$ for any fixed $k$. Choosing $k$ sufficiently large therefore gives a Fourier approximation of any prescribed fixed mean-square accuracy with polynomial support.

The same functions require superexponential-in-width monotone upper size at fixed small error, by Theorem~\ref{thm:main}. Mean-square approximation may sacrifice the inputs with exactly one one per block: their uniform probability is $(r/2^r)^w$. An upper approximation cannot sacrifice any of them. The sharp bounds above quantify the cost of that requirement.

\paragraph{Formal verification.} The ten numbered results have been formalized and checked in Lean; see \cite{LeanFormalization} for the formalization.

\paragraph{AI assistance.} Several AI models were used in exploring constructions, checking finite cases, and assisting with proof development. The author has verified the results and takes responsibility for them.

\end{document}